\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,indentfirst,microtype,xcolor}
\usepackage[hmargin=27mm,vmargin=25.5mm,headheight=14pt,headsep=11pt]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,
  linktoc=section,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={},pdftitle={The equivalence of Zariski cancellation in dimension three and Finston's translation conjecture}}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\tocsection}[3]{\indentlabel{\@ifnotempty{#2}{\makebox[2.15em][l]{\ignorespaces#1 #2.}}}#3}
\makeatother
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\OO}{\mathcal O}
\newcommand{\Z}{\mathbb Z}
\newcommand{\red}{\mathrm{red}}
\newcommand{\stacks}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\textup{#1}}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Fitt}{Fitt}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Tr}{Tr}
\title[Cancellation and Finston's translation conjecture]{The equivalence of Zariski cancellation in dimension three and Finston's translation conjecture}
\date{December 31, 2026}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\begin{document}
\begin{abstract}
Over each field of characteristic zero we prove that Zariski cancellation
in dimension three is equivalent to the assertion that every
proper additive group action on affine four-space is conjugate to a
coordinate translation. We prove that every such action has a polynomial
slice, settling Conjecture~2.1 of Finston (2007) and Conjecture~1 of
Deveney and Finston (2007).
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $k$ be a field of characteristic zero. Write $k^{[n]}$ for a polynomial
ring in $n$ variables over $k$ and $\A^n_k$ for its spectrum. The
cancellation problem in dimension three asks whether
\[
                  B[w]\simeq k^{[4]}\quad\Longrightarrow\quad B\simeq k^{[3]}
\]
for a commutative $k$-algebra $B$ and an indeterminate $w$. All
isomorphisms are over the ground field. Translation of $w$ defines an
action of the additive group $\Ga$ on $\A^4_k$. This action is proper.

For a $\Ga$-action on a variety $X$, properness means that the morphism
\begin{equation}\label{graph}
 j:\Ga\times X\longrightarrow X\times X,\qquad
                (\lambda,x)\longmapsto (x,\lambda\cdot x)
\end{equation}
is proper. By a \emph{coordinate translation} on $\A^4_k$ we mean an action
of the form
\[
          \lambda\cdot(y_1,y_2,y_3,t)=(y_1,y_2,y_3,t+\lambda)
\]
in some polynomial coordinate system defined over $k$.

\begin{main}\label{equiv}
For each field $k$ of characteristic zero the following assertions are
equivalent.
\begin{enumerate}
\item[\rm (i)] If $B[w]\simeq k^{[4]}$, then $B\simeq k^{[3]}$.
\item[\rm (ii)] Every proper $\Ga$-action on $\A^4_k$ is a coordinate translation.
\item[\rm (iii)] Every proper $\Ga$-action on $\A^4_k$ has geometric quotient
isomorphic to $\A^3_k$.
\item[\rm (iv)] The ring of invariants of every proper $\Ga$-action on
$\A^4_k$ is isomorphic to $k^{[3]}$.
\end{enumerate}
\end{main}

For $X=\Spec A$, the action on functions has the form
\[
 a(\lambda\cdot x)=\sum_{i\geq 0}\frac{\lambda^i}{i!}(D^ia)(x).
\]
Indeed, write the coefficient of $\lambda^i$ as $D_i(a)$.
The identity and multiplication laws give $D_0=\mathrm{id}_A$
and $D_1(ab)=aD_1(b)+bD_1(a)$. Comparing the coefficients of
$\lambda^i\mu$ in the action law for $\lambda+\mu$ gives
$(i+1)D_{i+1}=D_1D_i$. Thus $D=D_1$ has the stated expansion.
For each $a$ it terminates, so $D$ is locally nilpotent. The ring of
invariants is $\ker D$. An element $t$ such that $Dt=1$ is called a
\emph{slice}.

\begin{main}\label{slice}
Let $A=k[x_1,x_2,x_3,x_4]$, and let $D$ be the locally nilpotent
derivation of a proper $\Ga$-action on $\A^4_k$. Then there exists
$t\in A$ with $Dt=1$. In particular, for $R=\ker D$,
\[
                A=R[t],\qquad \A^4_k/\Ga\simeq\Spec R .
\]
The action is equivariantly trivial, i.e., isomorphic to the
action by addition on the second factor of $\Spec R\times\Ga$, and $R$ is a smooth finitely
generated $k$-algebra of dimension three.
\end{main}

For any locally nilpotent derivation on a domain over $k$, a slice gives
\begin{equation}\label{sliceformula}
                  A=(\ker D)[t],\qquad \ker D\simeq A/(t).
\end{equation}
In fact, if $D^{n+1}a=0$, then $a-(D^na)t^n/n!$ is killed by $D^n$.
Induction gives the expansion. Applying $D^n$ to a relation of degree
$n$ in $t$ gives $n!$ times its leading coefficient, proving uniqueness.
Thus the quotient map is the projection from a product. For $A=k^{[4]}$,
the equation $Dt=\sum_i(Dx_i)\partial t/\partial x_i=1$ gives smoothness
of $V(t)$ by the Jacobian criterion.

\begin{proof}[Proof of Theorem~\ref{equiv} from Theorem~\ref{slice}]
By (i) and Theorem~\ref{slice}, the invariant ring is a polynomial ring
$k[y_1,y_2,y_3]$. Adjoining the slice gives coordinates as in (ii).
For a coordinate translation the projection forgetting the last
coordinate gives (iii). For a geometric quotient $\pi:X\to Y$ one has
$\OO_Y=(\pi_*\OO_X)^{\Ga}$. Taking global functions gives (iv).

Conversely, given $B[w]\simeq k^{[4]}$, the algebra $B$ is finitely
generated since it is the quotient by $(w)$. Put $Y=\Spec B$. The map
\eqref{graph} for translation on $Y\times\A^1_k$ identifies its source
with the closed subscheme
\[
        (Y\times\A^1_k)\times_Y(Y\times\A^1_k)
             \subset (Y\times\A^1_k)^2.
\]
The inverse recovers $\lambda$ by subtraction. The kernel of
$\partial/\partial w$ is $B$, so (iv) gives (i).
\end{proof}

A derivation is \emph{triangular} if, in suitable coordinates, the
derivative of each coordinate is a polynomial in the preceding ones.

\begin{cor}\label{finston}
For every proper $\Ga$-action on $\A^4_{\C}$ the quotient morphism is a
Zariski locally trivial $\Ga$-torsor and the invariant ring is regular.
In particular, every proper triangular action on $\A^4_{\C}$ is
equivariantly trivial.
\end{cor}

\begin{proof}
The product and smoothness assertions of Theorem~\ref{slice} give
both conclusions.
\end{proof}

\subsection{Cancellation and additive group actions}
For the affine line, cancellation follows from the work of
Abhyankar, Eakin and Heinzer \cite{AEH} on coefficient rings.
Fujita \cite{Fu} and Miyanishi and Sugie \cite{MiS} settled the
case of the affine plane in characteristic zero. The geometry of open
surfaces enters their work through the characterization of the
affine plane. In dimension three the characteristic matters. Gupta
\cite{Gu} constructed counterexamples in positive characteristic.
Starting from a four-dimensional example over $\C$,
Chitayat \cite{Ch} and Asok, Dubouloz, Wendt and Wittich
\cite{ADWW} give counterexamples in characteristic zero in every
dimension at least four. See \cite[Example~2.4.9(i), $r=1$]{ADWW} for the
original example. For a variety $Y$ of dimension $n$ in such a construction,
the translation on $Y\times\A^1\simeq\A^{n+1}$ already has a slice.
Its quotient $Y$ distinguishes a product action from a coordinate
translation.

There are three questions for a given proper action. Does its geometric
quotient admit a Zariski open covering on which the action is a product
with $\Ga$? Is there one such product over the whole quotient? Is the
base of the product an affine space? The second question asks for a
slice by \eqref{sliceformula}. In the third, a choice of coordinates
on the base together with the slice gives a coordinate translation.

On the affine plane Rentschler \cite{Re} showed that over $\C$
a locally nilpotent derivation has the form $h(x)\partial_y$ in
suitable coordinates. If the action is free, the absence of roots forces $h$ to be a nonzero constant,
so rescaling $y$ gives a translation. In dimension three Snow
\cite{Sn} treated fixed point free triangular actions, and Deveney
and Finston \cite{DF94} proved that proper
actions on $\C^3$ are translations. Kaliman \cite{K04} obtained the same
conclusion for fixed point free actions. Deveney, Finston and Gehrke
\cite{DFG} exhibited fixed point free actions on $\C^4$ that fail to
be proper. In dimension five Winkelmann's example \cite{Wi} is proper
and Zariski locally trivial with a strictly quasi-affine quotient.
Deveney and Finston \cite{DF95} constructed a proper action on $\C^5$
for which even Zariski local triviality fails. Example~\ref{five} gives the computation for Winkelmann's action.

Deveney and Finston \cite[Corollary~2.3]{DF02} showed that a proper
action on $\C^n$ with finitely generated regular invariant ring is
Zariski locally trivial. They also proved that if $n-1$ polynomials
generate the invariant ring of a proper action on $\C^n$, then they
extend to a coordinate system \cite[Theorem~4.1]{DF02}.
For a proper action on $\C^4$ with finitely generated regular
invariant ring $R$, they considered the complement of the image of
$\C^4\to\Spec R$. They obtained a slice when this complement is
smooth and its irreducible components are pairwise disjoint
\cite[Theorem~3.1]{DF07}. Corollary~\ref{local} below gives a slice
under the sole additional hypothesis of finite generation.
We prove finite generation in Section~\ref{sec:integrality}.

For $\C^4$, Finston \cite[Conjecture~2.1, p.~227]{Fi} asked for
Zariski local triviality of every proper action. Deveney and Finston
\cite[Conjecture~1, p.~97]{DF07} asked for regularity of its invariant
ring and stated the corresponding local triviality and triangular
conclusions. Corollary~\ref{finston} answers these questions.
We call (ii) over $\C$ Finston's translation conjecture.
In 2013 Jaradat \cite{Ja} attributed the equivalent quotient
formulation (iii) to Finston. Dubouloz, Finston and Jaradat
\cite[pp.~1960, 1962]{DFJ} discussed the translation problem and
observed that (ii) implies (i) by translation on a cylinder.
The converse in Theorem~\ref{equiv} follows from the slice theorem.

Daigle and
Freudenburg \cite{DaF} proved finite generation of the kernel
of every triangular derivation in four variables. Deveney, Finston and van Rossum \cite{DFR} established global
triviality in the locally trivial triangular case. For proper actions,
Dubouloz and Finston \cite{DuF} proved the translation assertion for
twin-triangular derivations, in which the last two derivatives depend
only on the first two coordinates. Dubouloz, Finston and Jaradat
\cite{DFJ} proved it for all triangular actions. This also answers
Finston's Conjecture~2.2 \cite[p.~228]{Fi}. For actions preserving
a coordinate, finite generation follows from Bhatwadekar and Daigle
\cite{BD}, and Kaliman \cite[Theorem~0.1]{K18} proved the translation
assertion for proper actions. Kaliman also records an independent
proof by Bhatwadekar and Gupta \cite[p.~227, footnote~3]{K18}.
Here the invariant has to be a member of a polynomial coordinate system.
For free actions on smooth factorial affine varieties, Masuda
\cite[Theorem~3.6]{Ma} gave a criterion for the quotient morphism to
be a trivial affine line bundle when the invariant ring is finitely
generated and the morphism to its spectrum is equidimensional and
surjective. The criterion tests the fibres off a principal divisor
and birationality of the induced maps of quotients over its components.

\subsection{Outline of the proof}
The geometric quotient $Q$ is initially a separated algebraic space.
We compare it with a normal affine threefold obtained from finitely
many invariants. The compact surfaces in a completion over this
threefold control the missing locus. This gives a slice after removing
finitely many levels of any nonconstant invariant. A second consequence
is that every reduced closed subspace of $Q$ of dimension at most two
is affine.

We apply this last assertion to the image closure of a two-parameter
family of points. The family is obtained by composing the given action
with an ordinary translation of $\A^4$. A slice on the image closure
controls the leading terms in the filtration defined by $D$. These
terms yield a nonzero locally nilpotent derivation on $R$.

The second derivation gives a map from $\A^4$ to a normal affine
surface. Over a general point of a curve in the exceptional locus,
the fibre may consist of several planes. We use cohomology with compact
supports to prescribe the intersection numbers of transverse planes
with the individual planes on all local branches at once. The resulting
integers can have either sign. The polynomial part of a product of
characteristic polynomials with these exponents gives a finite
normalization over the henselized local rings of the surface. This proves finite generation
of $R$. The comparison of quotients then gives the slice.

\section{The quotient and its affine models}\label{sec:quotient}

Let $A=\C[x_1,\ldots,x_4]$, $X=\Spec A$, and let $D$ correspond to a
proper $\Ga$-action on $X$. Put $R=\ker D$.

The morphism $j$ in \eqref{graph} is affine and proper, hence finite.
Every geometric stabilizer is trivial, since $\Ga$ has no nontrivial
finite subgroup scheme in characteristic zero. The identity section
splits the finite algebra of the stabilizer over $X$ as a sum of
$\OO_X$ and a finite module with zero geometric fibres. By Nakayama's
lemma this module vanishes. The action is therefore free, and the proper
monomorphism $j$ is a closed immersion. By \cite[Tag~\stacks{06PH}]{SP},
\[
               \pi:X\longrightarrow Q=X/\Ga
\]
is an fppf torsor over an algebraic space. Thus $\pi$ is smooth with
geometrically integral fibres of dimension one, and $Q$ is smooth,
integral and of finite type, of dimension three. Its diagonal pulls back
to $j$ under $\pi\times\pi$, so $Q$ is separated. Descent gives
$\Gamma(Q,\OO_Q)=R$.

We take (co)homology on complex points with rational coefficients.
For a separated algebraic space of finite type one can use a separated
\'etale atlas of finite type. The relation on the atlas is closed in its
square, its projections are local analytic isomorphisms, and the
diagonal is open and closed in the relation. The quotient map is open,
whence the quotient is Hausdorff and second countable. Each point of the
atlas has an analytic neighbourhood whose square misses the closed
off-diagonal part of the relation. These neighbourhoods give analytic
charts. Proper maps induce proper maps on complex points, as one also
sees by compactifying over a compactification of the target and using
Chow's lemma to dominate the compactified source by a projective scheme
\cite[Tags \stacks{0F4D}, \stacks{088U}]{SP}.

Indeed, over the original target the source is dense and open
in its compactification and is closed there by properness.
Conversely, a space with compact complex points is proper, since it
is closed and analytically dense in a compactification with dense
open image. The density can be checked on an \'etale atlas.

In particular $Q$ is analytically a complex manifold. Local analytic
sections of $\pi$ combine by a partition of unity, using affine
combinations in each fibre, to give a continuous section. Hence $X$ is
homeomorphic to $Q\times\C$ and $Q$ is contractible. Poincar\'e duality
gives
\begin{equation}\label{qvanish}
                       H_c^i(Q)=0\qquad (i<6).
\end{equation}

\begin{lemma}\label{nocomplete}
There is no complete integral curve in $Q$.
\end{lemma}
\begin{proof}
Such a curve would be a scheme by \cite[Tag~\stacks{0ADD}]{SP}.
Its normalization would give a finite map from a smooth projective
curve $C_1$ to $Q$. The pulled back torsor is finite over $X$, hence
affine. On schemes $\Ga$-torsors are classified by $H^1(\OO)$, since
fppf and Zariski cohomology agree for quasi-coherent sheaves
\cite[Tags \stacks{03AJ}, \stacks{03DW}]{SP}.
Consequently the torsor is glued by translations. Adding the section
at infinity $B_\infty$ gives a projective ruled surface $P$. In the
reciprocal coordinate the transitions are $v\mapsto v/(1+cv)$, so
$B_\infty$ has trivial normal bundle. Successive restriction to the
section gives $h^0(P,\OO_P(mB_\infty))\le m+1$ for $m\ge0$.
Indeed $\OO_P(mB_\infty)/\OO_P((m-1)B_\infty)\simeq\OO_{B_\infty}$
for $m>0$, and $h^0(P,\OO_P)=1$. Two
algebraically independent regular functions on the affine surface have
poles bounded by some $dB_\infty$. Their monomials of total degree at
most $n$ give $\binom{n+2}{2}$ independent sections for $m=nd$, a
contradiction.
\end{proof}

It follows that $Q$ contains no positive-dimensional complete closed
subspace. Indeed, on a projective birational model of a positive-dimensional
integral component one can cut out a curve meeting the isomorphism
locus.

For $0\ne f\in A$ put $\deg_D f=\max\{i:D^if\ne0\}$. The Leibniz rule
gives additivity on products, so $R$ is factorially closed in $A$, i.e.,
both factors of any nonzero product in $R$ belong to $R$. Since
$D\ne0$, we can choose $b\in A$ with $a=Db\in R\setminus\{0\}$
by taking the penultimate nonzero term in a sequence of iterates.
For a function $h$ we denote localization at $h$ and the
corresponding principal open by the subscript $h$.
Applying \eqref{sliceformula} to $b/a$ gives
\[
             A_a=R_a[b/a],\qquad Q_a\simeq\Spec R_a .
\]
Thus $R_a$ is finitely generated and $\trdeg_{\C}R=3$.

\begin{lemma}\label{model}
Let $B\subset A$ be a factorially closed $\C$-subalgebra of
transcendence degree $m$, where $m=2$ or $3$. Suppose $0\ne a\in B$
and $B_a$ is finitely generated. There is a normal finitely generated
subalgebra $B_0\subset B$ containing $a$ and any prescribed finite subset
of $B$, with $(B_0)_a=B_a$, such that every component of $V_X(a)$
dominates a divisor of $Y=\Spec B_0$. Delete from $Y$ the components of
$V_Y(a)$ not so dominated, obtaining $W$. The local rings of $W$ in
codimension one are precisely the $B_{(h)}$ for prime elements $h$ of
$B$, and $\Gamma(W,\OO_W)=B$.
\end{lemma}
\begin{proof}
By factoring in $A$ we see that $B$ is a unique factorization domain,
its prime elements remain prime in $A$, and $hA\cap B=hB$ for each
such element. In particular the $h$-adic valuation on $\Frac A$
restricts to the valuation with ring $B_{(h)}$ on $K=\Frac B$. Write
$\kappa=\Frac(B/hB)$ and $\kappa'=\Frac(A/hA)$. Then
\[
       \trdeg_\kappa\kappa'\le\trdeg_K\Frac A=4-m,\qquad
       \trdeg_{\C}\kappa=m-1 .
\]
Indeed, lifts to $A_{(h)}$ of elements algebraically independent over
$\kappa$ are independent over $K$. In a relation divide the coefficients
by $h^d$, where $d$ is their least valuation, and reduce modulo $h$. This
proves the inequality, hence the lower bound $m-1$ since
$\trdeg_{\C}\kappa'=3$. For the upper bound lift independent residues
to $B_{(h)}$ and adjoin $h$ to the lifts. Independence follows by
reducing the term of lowest $h$-degree in a putative relation.

For each prime factor $h$ of $a$ include $h$ and $m-1$ elements of
$B$ independent modulo $h$ in the prescribed set. Adjoin $a$ and the
numerators of generators of $B_a$, then normalize the algebra generated
by this finite set in $K$. Normalization is finite and stays in $B$
by integral closedness. In the resulting $B_0$ the prime
$\mathfrak p_h=hB\cap B_0$ has height one by the residue dimension.
The inclusion $(B_0)_{\mathfrak p_h}\subset B_{(h)}$ is local between
discrete valuation rings in the same field, hence is equality. This
proves the assertion over $V_Y(a)$. Off it the assertion follows from
$(B_0)_a=B_a$. Intersecting the local rings gives $\Gamma(W,\OO_W)$ by
normality and $B$ by unique factorization.
\end{proof}

Apply Lemma~\ref{model} to $R$ and consider the resulting birational map
\[
                    q:Q\longrightarrow Y=\Spec B_0 .
\]
Every prime divisor of $Q$ dominates a divisor of $Y$. This holds over
$Y_a$ by the product description. The components of $Q\setminus Q_a$ pull
back to the components of $V_X(a)$ since $\pi$ is smooth and surjective
with geometrically integral fibres. Over the generic point of a divisor
of $Y$ a positive-dimensional fibre component would have closure of
dimension at least three, which is impossible. Thus $q$ is quasi-finite
at all points of codimension one. By Zariski's main theorem for algebraic
spaces \cite[Tag~\stacks{082I}]{SP} and normality of $Y$, the
quasi-finite locus maps isomorphically onto an open subset $V$ of $Y$.
The inverse section of $q$ over $V$ has closed image by separatedness.
Its image is dense in the integral space $q^{-1}V$, so it equals
$q^{-1}V$. Thus
\begin{equation}\label{qopen}
           q^{-1}V\simeq V,\qquad \dim(Q\setminus q^{-1}V)\le1 .
\end{equation}
Each point of the complement lies on a positive-dimensional fibre
component contained in the complement. Its closure thus has dimension
one and its image is a closed point. There are only finitely many such
curves, so their images form a finite set. Put $Z=Y\setminus V$.

\section{The boundary of the quotient}\label{sec:boundary}

Compactify $Q$ over a projective closure of $Y$, take the reduced closure
of $Q$, blow up the boundary ideal and resolve singularities, preserving
the regular locus in the last step
\cite[Tag~\stacks{0F4D}]{SP}, \cite[Theorem~5.1.1]{Tem}. This gives a
smooth proper algebraic space $\bar M$. Over $Y$ we obtain
\[
                   Q\subset M\xrightarrow{\,f_0\,}Y
\]
with $f_0$ proper birational. The reduced boundary $D_0=M\setminus Q$
is a divisor or empty since the boundary ideal has become invertible.
The arguments below also apply after a proper birational modification
of $M$ preserving $Q$, with smooth source and divisorial boundary.
One can compactify the modified space over the same projective closure
and resolve outside it.

The inverse section over $V$ has closed dense image in $f_0^{-1}V$, so
$f_0^{-1}V=q^{-1}V$. Outside $f_0(D_0)$ the map $q$ is proper. Its
closed fibres there are finite by Lemma~\ref{nocomplete}, hence the map
there is finite birational and thus an isomorphism. Consequently
\[
                            f_0(D_0)=Z .
\]
By \eqref{qopen} every surface contracted to a point lies in $D_0$.
Conversely every compact integral surface in $M$ maps to a point since
$Y$ is affine. Denote the compact components of $D_0$ by $F_i$ and the
other components by $S_j$.

\begin{lemma}\label{boundaryclasses}
The boundary $D_0$ has no compact connected component. Moreover
\[
        H_c^2(M)=\sum_i\Q[F_i],\qquad
        H_c^2(M)\longrightarrow H_c^2(D_0)\ \text{is surjective},
\]
where $[F_i]$ denotes the Poincar\'e dual of the fundamental class.
\end{lemma}
\begin{proof}
Since $M$ is connected and noncompact, $H_c^0(M)=0$. The exact
sequence for $Q\subset M$ and \eqref{qvanish} give $H_c^0(D_0)=0$
and the asserted surjectivity.

By Chow's lemma \cite[Tag~\stacks{088U}]{SP} and resolution, a smooth
projective scheme dominates $\bar M$ properly and birationally.
Restriction gives $\nu:N\to M$ and a projective birational morphism
$h=f_0\nu:N\to Y$ of schemes. Indeed, for a locally closed immersion
$i:N\hookrightarrow\mathbb P^m$ the map $(i,h)$ to $\mathbb P^m\times Y$
is a proper immersion and hence a closed immersion.
Consider the ordinary Leray spectral
sequence
\[
              H^r(Y,R^s h_*\Q)\ \Longrightarrow\ H^{r+s}(N).
\]
The locus of fibres of dimension at least $d>0$ has dimension at most
$2-d$, since its inverse image is a proper closed subset of $N$.
By proper base change the algebraically constructible sheaves
$R^s h_*\Q$ thus have support of dimension at most one for $s=1,2$
and at most zero for $s=3,4$. On an affine variety an algebraically constructible
sheaf supported in dimension at most $e$ has vanishing cohomology in
degrees above $e$, by Artin vanishing \cite[Theorem~3.59]{MS} applied
after the shift $[e]$ into $ {}^pD^{\le0}$. Hence the terms with
$r+s=4$ and $r>0$ vanish. The edge map embeds $H^4(N)$ into the sum of
the fourth cohomology groups of the finitely many two-dimensional
fibres.

Dualizing, we see that $H_4(N)$ is generated by the surface components
of these compact fibres. Indeed in top Borel--Moore homology one can
discard the singular loci of the components, their intersections and
the lower dimensional components. The map $\nu_*$ on ordinary fourth
homology is surjective, since for $\alpha\in H_c^2(M)$ the projection
formula and the degree one property give
\[
          \nu_*(\nu^*\alpha\cap[N]_{\rm BM})
                    =\alpha\cap[M]_{\rm BM}.
\]
The surface classes push forward to multiples of the fundamental
classes of the $F_i$ or to zero. Duality proves the assertion.
\end{proof}

We use the following intersection argument in dimensions two and three.

\begin{lemma}\label{intersections}
Let $P\to Y'$ be proper birational from a normal integral algebraic
space of dimension $n=2$ or $3$ to a normal affine variety. Let $E_i$
be finitely many distinct compact prime divisors in the regular locus
of $P$. For each $i$ take a smooth projective birational model
$\ell_i:L_i\to E_i$ and a very ample class $A_i$ on $L_i$. For
$\alpha\in H^2(P,\Q)$ put
\[
     \langle\alpha\rangle_i
       =\int_{L_i}\ell_i^*(\alpha|_{E_i})\, A_i^{n-2},\qquad
     G_{ij}=\langle c_1(\OO_P(E_j))\rangle_i .
\]
Join two distinct indices by an edge if their divisors meet.
All vector inequalities below are componentwise.
Then $G$ is invertible. If $Gt=b\ge0$, then $t\le0$, with strict
inequality throughout each connected component of the intersection
graph on which $b$ is not identically zero.
\end{lemma}
\begin{proof}
For $i\ne j$ the canonical section for $E_j$ pulls back to a nonzero
section on $L_i$ with a nonempty zero divisor precisely when $E_i$
meets $E_j$. Hence $G_{ij}\ge0$, with strict inequality exactly along
edges.

Fix a connected block, mapping to a single point $p$. Pull back a
nonzero regular function vanishing at $p$ and write its divisor as
$\sum m_i E_i+H$, summing over this block. All $m_i>0$ and the
residual Cartier divisor $H$ is effective, since $P$ is normal
and all the codimension-one coefficients of $H$ are nonnegative. The strict transform of a
prime divisor of the function through $p$ lies in $H$ and meets the
fibre by properness. Here the map is an isomorphism over the generic
point of every divisor by the dimension argument of
Section~\ref{sec:quotient} and normality. The fibre is connected by
\cite[Tag~\stacks{0AYI}]{SP} and lies in the support
of the pullback divisor. Thus the block must meet $H$, for otherwise
its union would be a nonempty proper open and closed subset of the
fibre. Intersecting with the principal divisor gives $Gm\le0$ on the
block with at least one strict inequality.

At a maximum of $t_i/m_i$ on this block we have
\[
      b_i=\frac{t_i}{m_i}(Gm)_i+
            \sum_{j\ne i}G_{ij}m_j
               \left(\frac{t_j}{m_j}-\frac{t_i}{m_i}\right).
\]
A positive maximum propagates to every neighbour, contradicting the
strict inequality in some row. A zero maximum likewise propagates,
forcing $b$ to vanish on the block. Applying the result to both $t$
and $-t$ in the kernel proves invertibility.
\end{proof}

\begin{lemma}\label{boundarydivisor}
Restriction $H_c^2(M)\to\bigoplus_i H^2(F_i)$ is injective.
There is no effective Cartier divisor on $D_0$ with nonempty compact
support disjoint from all the $S_j$.
\end{lemma}
\begin{proof}
Extension by zero to $\bar M$ sends $[F_i]$ to
$c_1(\OO_{\bar M}(F_i))$ by naturality of Poincar\'e duality for an
open immersion and the divisor class formula on a smooth manifold.
The latter formula follows also by computing the multiplicity on a
transverse disk at a smooth point of the divisor. Thus on the
generators in Lemma~\ref{boundaryclasses} the pairings of
Lemma~\ref{intersections} give precisely $G$ for the $F_i$. Its
invertibility proves injectivity.

Suppose such a divisor exists, with support $K$. Set
\[
               E=\bar M\setminus M,\qquad
               \Delta=\bar M\setminus Q .
\]
Then $D_0=\Delta\setminus E$ and $K$ is closed in $\Delta$ by
compactness. Glue the divisor line bundle on $D_0$ to the trivial
bundle on $\Delta\setminus K$ by its canonical section off $K$.
The resulting topological line bundle has first Chern class
$\beta\in H^2(\Delta)$ vanishing on $E$ and on every closure $\bar S_j$.
As $H_c^3(Q)=0$, $\beta$ lifts to $\alpha\in H^2(\bar M)$. Since
$\alpha|_E=0$, it comes from $H_c^2(M)$, so
\[
                 \alpha=\sum_i t_i\,c_1(\OO_{\bar M}(F_i)).
\]
The canonical section is generically nonzero on every component of
the reduced boundary. On the projective models of the $F_i$ its zero
divisors are effective and at least one is nonempty. Pairing gives
$Gt=b\ge0$ with $b\ne0$. Thus $t\le0$ and one block has all coefficients
strictly negative. This block meets some $S_j$ by
Lemma~\ref{boundaryclasses}. Pull the equality back to a smooth
projective surface dominating $\bar S_j$ birationally and pair with a
very ample class. The left side is zero, whereas the right side is
strictly negative since the pullbacks of the $F_i$ are effective and
one with negative coefficient is nonempty. This is a contradiction.
\end{proof}

\begin{lemma}\label{open}
Let $Y'$ be a normal variety and $Z'\subset Y'$ closed of pure
codimension one or empty. The immersion $Y'\setminus Z'\to Y'$ is
affine over a neighbourhood of each point of codimension at most two.
\end{lemma}
\begin{proof}
On the local spectrum at such a point the complement is affine.
For a point in $Z'$ of codimension one the local ring is a discrete
valuation ring. In codimension two it is excellent and normal and
the deleted set has dimension one, so \cite[Tag~\stacks{0EB7}]{SP}
applies.

On an affine neighbourhood choose generators $g_i$ of the ideal of
$Z'$. On the local complement the principal opens defined by the $g_i$
cover, so $1=\sum b_i g_i$ for global functions $b_i$ there.
Sections on the complement are computed by the equalizer for the
finite cover by these principal opens and their pairwise intersections.
This equalizer commutes with localization. Thus the functions and
the equality descend to the complement in a smaller principal
neighbourhood. If $H$ is its ring of sections, the same localization
argument identifies each member of the cover with $\Spec H_{g_i}$.
The equality makes these opens cover $\Spec H$, proving affineness.
\end{proof}

\begin{cor}\label{local}
The set $Z$ is empty or pure of dimension two. If $R$ is finitely
generated, then $Q\simeq\Spec R$ and $D$ has a slice. For every
nonconstant $u\in R$ there is a nonzero $p\in\C[T]$ such that
$Q_{p(u)}$ is affine and $D$ has a slice on $A_{p(u)}$.
\end{cor}
\begin{proof}
Suppose $Z$ has a curve component $C_0$. Extend by zero a generator
of $H_c^2$ of a nonempty smooth open of $C_0$ disjoint from the other
components. The resulting class in $H_c^2(Z)$ pulls back nontrivially
under the proper surjection $D_0\to Z$. Indeed, take the morphism
$\nu:N\to M$ used in the proof of Lemma~\ref{boundaryclasses}.
In $N\times_M D_0$ take the closure of a closed point of the fibre over the generic point
of $C_0$. This gives an integral curve finite and surjective over
$C_0$, by properness and nonconstancy. Restricting the class from $Z$
to $C_0$ gives the extension by zero from the same open. On smooth
opens after omitting
finitely many points, pullback on top compactly supported cohomology
multiplies the orientation class by the positive degree. Extension by
zero across the omitted points is an isomorphism in degree two.
Yet the class on $D_0$ restricts to zero on each $F_i$, since these
map to points. Lifting by Lemma~\ref{boundaryclasses} contradicts
Lemma~\ref{boundarydivisor}. An isolated point of $Z$ would give a
nonempty compact open and closed subset of $D_0$, also impossible.

If $R$ is finitely generated take $B_0=R$. Every prime divisor of
$Y$ is defined by a prime element $h$ of $R$ and dominated by
$V_X(h)$ since $hA\cap R=hR$. Its generic point belongs to $V$ by
\eqref{qopen}. Thus $Z$ is empty. A $\Ga$-torsor on an affine scheme
is trivial by vanishing of $H^1(\OO)$, giving the slice.

In general include $u$ in $B_0$. Away from the finite image of the
non-quasi-finite locus, $q$ is the open immersion with complement
given by $Z$. By Lemma~\ref{open} the union of the open subsets of
$Y$ over which $q$ is affine contains all points of codimension at most
two. Its complement is finite. Choose $p\ne0$ vanishing at the values
of $u$ on this finite set. Then $Q_{p(u)}$ is affine over the affine
scheme $Y_{p(u)}$, and trivializing the torsor gives the assertion.
\end{proof}

\section{Closed surfaces in the quotient}\label{sec:surfaces}

Let $T\subset Q$ be a reduced irreducible closed surface. Normalize
its closure in $M$ to obtain a finite map $j_1:N_1\to M$. By
\eqref{qopen} a dense open of $T$ maps isomorphically to its image.
Thus $N_1$ maps properly and birationally to the normalization $Y_1$
of the closure of $q(T)$ in $Y$, a normal affine surface. The map
lifts to the normalization by normality of $N_1$. The lift is proper
by the closed graph factorization over $Y$, since $Y_1\to Y$ is
separated and $N_1\to Y$ is proper. Put
$L_1=(j_1^{-1}D_0)_{\red}$. This is empty or a curve, since $D_0$
is Cartier if nonempty and $N_1$ is integral. It is a scheme by
\cite[Tag~\stacks{0ADD}]{SP}.

\begin{lemma}\label{surfaceboundary}
The curve $L_1$ has no compact connected component.
\end{lemma}
\begin{proof}
Suppose $K$ is such a component. It is algebraically open and closed,
since each integral curve is analytically connected, as is seen on its
normalization. Give $Z_1=j_1(K)$ the reduced structure and write
$I=\mathcal I_{D_0}$ and $J=\mathcal I_{Z_1}$ on $M$. On
$N_1\setminus(L_1\setminus K)$ we have
\[
       (J\OO_{N_1})^n\subset (I\OO_{N_1})(J\OO_{N_1})
\]
for large $n$. Indeed, $J\OO_{N_1}$ vanishes on the zero set of
$I\OO_{N_1}$ there, so some power lies in $I\OO_{N_1}$, and we
multiply once more.

Blow up $I+J^n$ on $M$ and resolve, keeping $Q$ fixed. Write
$M'$ for the resulting smooth space and $D'$ for its reduced boundary.
Normalize the closure of $T$ in $M'$ to get $j':N'\to M'$. The same normalization and closed graph arguments give a proper
birational map $N'\to N_1$, hence a surjection. The inverse image
$K'$ of $K$ is thus a nonempty compact open and closed subset of
$(j')^{-1}D'$.

On $M'$ divide the two sets of local generators of $I$ and $J^n$ by a
local generator of the invertible ideal $(I+J^n)\OO_{M'}$. The two
resulting sets have no common zero. The first set vanishes along every
noncompact boundary component. Indeed, such a component cannot map
entirely into $Z_1$ by properness, and vanishing holds over
$D_0\setminus Z_1$. The second set vanishes on $K'$ by the displayed
inclusion and the vanishing of $J$ there. Cancellation of the local
generator on $N'$ is valid since $N'$ is integral with generic point
over $Q$. It follows that $j'(K')$ misses every noncompact component
of $D'$.

Retaining the full scheme structure of the inverse image, write
\[
           W=N'\times_{M'}D'=W_+\sqcup W_-,
           \qquad |W_+|=K'.
\]
Put $B=j'_*\OO_{N'}$ and let $B_\pm$ denote the finite direct images
of $\OO_{W_\pm}$ on $D'$. We claim that $\Fitt_0(B)$ is an invertible
ideal with zero set $\Supp B=\overline T$ in $M'$. At a closed point
of the support on an \'etale chart the finite algebra over the local
ring is Cohen--Macaulay of dimension two at each maximal ideal, by
normality of the surface. Two parameters of the base modulo the
annihilator of the module remain parameters in these localizations
by finiteness. Thus they form a regular sequence on the module. Its
depth is two over a regular local ring of dimension three. By the
Auslander--Buchsbaum formula it has a free resolution of length one,
and the presentation matrix is square with nonzero determinant since
the module has rank zero. This proves invertibility at closed points,
hence everywhere. The determinant remains a nonzerodivisor on $D'$,
which is reduced with no component contained in $\overline T$.

Finite direct image commutes with base change, so the formulas for
Fitting ideals \cite[Tag~\stacks{07ZA}]{SP} give
\[
              \Fitt_0(B_+)\Fitt_0(B_-)=\Fitt_0(B)\OO_{D'} .
\]
In a local ring, if $I_1 I_2=(d)$ with $d$ a nonzerodivisor, write
$d=\sum u_i v_i$ with $u_i\in I_1$, $v_i\in I_2$. One of the
$u_i v_i/d$ is a unit. For this $i$ both factors are nonzerodivisors
and $I_1v_i\subset(u_iv_i)$ gives $I_1=(u_i)$ by cancellation.
Likewise $I_2=(v_i)$. Thus $\Fitt_0(B_+)$ defines an effective Cartier
divisor on $D'$ supported precisely on $j'(K')$. This contradicts
Lemma~\ref{boundarydivisor} applied to $M'$.
\end{proof}

\begin{prop}\label{affine}
Every reduced closed subspace strictly contained in $Q$ is affine.
\end{prop}
\begin{proof}
For $T$ as above resolve $N_1$ along $L_1$, leaving $T^\nu$, the
normalization of $T$, unchanged. This can be done by removing the
finitely many singular points in $T^\nu$, resolving and gluing back
$T^\nu$ along its regular locus. Denote the resulting normal surface
by $P$. Its reduced boundary $P\setminus T^\nu$ still has no compact
connected component by Lemma~\ref{surfaceboundary}, since the proper
map $P\to N_1$ has connected fibres over the normal surface.
In fact the inverse image of each connected component is connected.
A separation would give disjoint closed images by connectedness of
the fibres and properness. A compact inverse image would have compact
image. The
boundary curves are Cartier as they lie in the regular locus of $P$.

Write $E_i$ for the compact boundary curves and $B_1$ for the sum of
the others. Set $G_{ij}=E_i\cdot E_j$ and $b_i=E_i\cdot B_1$, taking
degrees on the normalizations of the $E_i$. On each connected block
$b\ge0$ is nonzero. Apply Lemma~\ref{intersections} to $P\to Y_1$ and
the $E_i$. It gives $G^{-1}(-b)>0$. Thus for sufficiently small
rational $\epsilon>0$ we have a positive rational solution of
\[
                     Gw=-b+\epsilon\mathbf 1 .
\]
The divisor $B_1+\sum_i w_i E_i$ has degree $\epsilon$ on each $E_i$.
If there are no compact boundary curves take $B_1$ alone. Every other
compact integral curve meets the boundary, since otherwise its finite
image under $T^\nu\to T$ would contradict Lemma~\ref{nocomplete}.
Hence the divisor has positive degree on all compact integral curves.

After clearing denominators its line bundle is ample on each closed
fibre over $Y_1$. Indeed, the fibres have dimension at most one, hence
are schemes, and the degree criterion applies even to nonreduced fibres
\cite[Tags \stacks{0ADD}, \stacks{0B5Y}]{SP}. By
\cite[Tag~\stacks{0D3A}]{SP} the bundle is relatively
ample over a neighbourhood of every closed point, hence relatively
ample. Since $Y_1$ is affine and $P\to Y_1$ is proper, a high power
gives a closed immersion into projective space over $Y_1$. Adjoining
the corresponding power of the canonical section as an extra coordinate
still gives a closed immersion, by projection onto the original
coordinates and properness. The standard open where this coordinate
is nonzero cuts out $T^\nu$, proving it affine. Affineness descends
under finite surjections \cite[Tag~\stacks{07VS}]{SP}, so $T$ is affine.

An integral closed curve in $Q$ is a scheme by
\cite[Tag~\stacks{0ADD}]{SP}. Its normalization is a smooth projective
curve minus a nonempty finite set by Lemma~\ref{nocomplete}, hence is
affine. Finite descent again gives affineness of the curve. Finally,
the disjoint union of the reduced irreducible components of any strict
reduced closed subspace is affine and maps finitely and surjectively
to that subspace.
\end{proof}

\section{Two additive group actions}\label{sec:flow}

We use a second action on $X$ to construct a derivation of $R$.
Applying the two actions successively to
a chosen point of $X$ gives a family whose image in $Q$ lies in an affine
closed subspace.

Put $A_n=\ker D^{n+1}$ for $n\geq 0$ and $A_n=0$ for $n<0$.
The Leibniz formula gives a graded embedding
\[
 G=\operatorname{gr}_D A=\bigoplus_{n\geq 0} A_n/A_{n-1}
 \lhook\joinrel\longrightarrow R[t],\qquad
 [h]_n\longmapsto \frac{D^nh}{n!}\,t^n .
\]
Here $t$ is an indeterminate. We have $[b]_1=at$ and hence
$G_a=R_a[t]$. We shall use $t=(at)/a$ in $\Frac G$. The derivation induced by $D$ in degree $-1$
is $\partial_t$.

\begin{prop}\label{flow}
Let $\theta$ be a locally nilpotent derivation of $A$ with
$\theta(R)\ne 0$. Its highest homogeneous part for the above
filtration exists and acts on $\Frac G$ as $t^r E$, where $r\geq 0$,
$E$ is a nonzero locally nilpotent derivation of $R$, and $Et=0$.
\end{prop}

\begin{proof}
On each of the four generators of $A$ the derivation
$\exp(yD)\theta\exp(-yD)$ has polynomial value in $y$. Its
coefficient of $y^j$ is $(\ad_D)^j\theta/j!$, where
$\ad_D(\theta)=[D,\theta]$. Thus $(\ad_D)^j\theta=0$ for all $j$
larger than some fixed integer $m$. The identity
\[
 D^l\theta(h)=\sum_{j=0}^l\binom lj
          ((\ad_D)^j\theta)(D^{l-j}h)
\]
gives $\theta A_n\subset A_{n+m}$. Let $r$ be the least integer
such that $\theta A_n\subset A_{n+r}$ for every $n$. We have
$r\geq 0$ since $\theta A_0\ne 0$. By minimality the homogeneous
derivation $\delta$ defined by
$\delta([h]_n)=[\theta h]_{n+r}$ is nonzero. It is locally
nilpotent on $G$ since $\delta^j([h]_n)=[\theta^j h]_{n+jr}$.

By homogeneity, using $t=(at)/a$, we can write
\[
 \delta h=t^r E(h)\quad(h\in R),\qquad \delta t=c\,t^{r+1}
\]
for a derivation $E$ of $R$ and $c\in\Frac R$.
We first prove that $c\in R$. If a derivation maps $A_n$ into
$A_{n+d}$ for every $n$, its commutator with $D$ in the order
$[D,-]$ maps $A_n$ into $A_{n+d-1}$. Passing to the indicated
quotients takes this commutator to the commutator with $\partial_t$.
In particular $P=(\ad_D)^{r+1}\theta$ kills $R$ and $Pb\in A_0$.
Extending $E$ by $Et=0$, we obtain
\[
 (\ad_{\partial_t})^{r+1}
       (t^r E+c\,t^{r+1}\partial_t)=(r+1)!\,c\,\partial_t,
 \qquad Pb=[Pb]_0=(r+1)!\,ca .
\]
Since $A_a=R_a[b/a]$, this determines $P$ on $\Frac A$ and gives
$P=(r+1)!\,cD$. The action of $D$ has no fixed points, so
$\sum_i v_i Dx_i=1$ for some $v_i\in A$. It follows that
\[
 c=\frac{1}{(r+1)!}\sum_i v_i Px_i\in A\cap\Frac R=R ,
\]
where the last equality follows by applying $D$.

We now show that $c$ vanishes. Fix $x_0\in X(\C)$ with
$a(x_0)\ne 0$. With parameters $u,z$ and $u\ne 0$ put
\[
 x(u,z)=\exp(zu^r\theta)\exp(u^{-1}D)x_0 .
\]
Thus the $D$-action is applied first to the point. Define
\[
 \rho:G\longrightarrow\C[z],\qquad
 F\longmapsto \big(\exp(z\delta)F\big)(x_0,1)
\]
by evaluation in $R[t]$. Then $\rho(F)'=\rho(\delta F)$.
For $h\in A_n$, pulling back in the reverse order gives
\begin{equation}\label{twoactions}
 \begin{aligned}
 u^n h(x(u,z))
   &=\sum_{j\geq0}\frac{z^j}{j!}
      \sum_{i=0}^{n+rj} u^{n+rj-i}\frac{(D^i\theta^j h)(x_0)}{i!}
       \in\C[u,z],\\
 \left.u^n h(x(u,z))\right|_{u=0}&=\rho([h]_n).
 \end{aligned}
\end{equation}
Indeed the outer sum is finite, and the term $i=n+rj$ in the
inner sum gives the evaluation of $\delta^j([h]_n)$ at $(x_0,1)$.
In particular $h(x(u,z))$ is polynomial for every $h\in R$.

Let $T$ be the reduced closure of the image of $(u,z)\mapsto
\pi(x(u,z))$ in $Q$. It is a strict closed subspace, since a
dense image would give a dominant map from an open set of the
parameter plane to the threefold $Q_a=\Spec R_a$. The parameter
space is reduced, so the family factors through $X_T=X\times_Q T$.
By Proposition~\ref{affine}, $T$ is affine. Choose a slice $\tau$
on the trivial torsor $X_T\to T$. On $(X_T)_a$ the difference
$\tau-b/a$ descends to $T_a$. As $T_a$ is closed in $\Spec R_a$,
this difference is the restriction of $h/a^l$ for some $h\in R$
and $l\geq 0$.

By \eqref{twoactions}, $a(x(u,z))$ reduces at $u=0$ to $\rho(a)$,
which is nonzero since $\rho(a)(0)=a(x_0)$. In the discrete
valuation ring $\C(z)[u]_{(u)}$, the denominator $a(x(u,z))$ is
therefore a unit, and both $ub(x(u,z))$ and $h(x(u,z))$ are regular.
As $\tau(x(u,z))$ is regular on the parameter space $u\ne 0$,
we conclude that
\[
 u\tau(x(u,z))\in\C(z)[u]_{(u)}\cap\C[z][u,u^{-1}]=\C[u,z].
\]
Reducing at $u=0$ gives
\[
 T_0(z)=\left.u\tau(x(u,z))\right|_{u=0}
        =\frac{\rho(at)}{\rho(a)}\in\C[z],\qquad T_0(0)=1.
\]
The map $\rho$ extends to $G_a\to\C(z)$, with $\rho(t)=T_0$,
and the differentiation identity extends by the quotient rule.
Hence
\[
                     T_0'=\rho(c)\,T_0^{r+1}.
\]
Since $\rho(c)$ is a polynomial and $r\geq 0$, a nonzero
right hand side would have degree at least $\deg T_0$, which is
impossible. Thus $\rho(c)=0$ and
$c(x_0)=0$. Varying $x_0$ in $X_a$ gives $c=0$.

Now $\delta^j h=t^{rj}E^jh$ for every $h\in R$, so $E$ is locally
nilpotent. If $E=0$, then $\delta$ vanishes on $R_a[t]$, contrary
to its construction.
\end{proof}

\begin{cor}
There is a locally nilpotent derivation $\widetilde E$ of $A$ commuting with
$D$ and restricting to a nonzero locally nilpotent derivation of $R$.
In particular the given action extends to a generically free
$\Ga^2$-action on $X$.
\end{cor}

\begin{proof}
Since $\trdeg_{\C}R=3$, some coordinate partial derivative
$\theta$ is nonzero on $R$. With $r,E$ as in Proposition~\ref{flow}
take
\[
                     \widetilde E=\frac{1}{r!}(\ad_D)^r\theta .
\]
The computation of $P$ and the vanishing of $c$ give $[D,\widetilde E]=0$.
The degree zero derivation induced by $\widetilde E$ on $G$ is
$(\ad_{\partial_t})^r(t^rE)/r!=E$, acting on coefficients.
In particular $\widetilde E|_R=E$. For every $h\in A_n$ some iterate of
$\widetilde E$ takes $h$ into $A_{n-1}$, by local nilpotence on $G$.
Induction on $n$ proves local nilpotence on $A$. The commuting
vector fields are generically independent since $E\ne 0$, and a
zero-dimensional subgroup of $\Ga^2$ in characteristic zero is trivial.
\end{proof}

\section{The surface of common invariants}\label{sec:base}

Fix $E$ as above and put
\[
       C=\ker(E:R\to R),\qquad S=\Spec C,\qquad
       f:X\xrightarrow{\pi}Q\longrightarrow S .
\]
The ring $C$ is factorially closed in $R$ and hence in $A$.
Thus it is a unique factorization domain with units $\C^*$.
Every prime element of $C$ stays prime in $A$.

\subsection{Finite generation of $C$}
Choose $s\in R$ with $0\ne Es\in C$. Applying \eqref{sliceformula}
to $s/(Es)$ after inverting $Es$ gives $\trdeg_{\C}C=2$.
Take a nonconstant $u\in C$ and use Corollary~\ref{local} to
obtain a slice $t_1$ of $D$ in $A_{p(u)}$ for a nonzero
$p\in\C[T]$. For $g=(Es)p(u)$ we have
\begin{equation}\label{product}
       R_g=C_g[s],\qquad A_g=C_g[s,t_1],\qquad Dt_1=1 .
\end{equation}
In particular $C_g$ is of finite type over $\C$, by setting the
two variables equal to zero.

Apply Lemma~\ref{model} to $C$ and $g$. It gives a normal affine
surface $Y_C$ of finite type and an open subset $W\subset Y_C$ with
$\Gamma(W,\OO_W)=C$. The complement is empty or a union of curves.
By Lemma~\ref{open}, the inclusion $W\hookrightarrow Y_C$ is affine
near every point of $Y_C$, since all points have codimension at most
two. Hence $W$ is affine and $C$ is finitely generated. Thus $S$ is
a normal affine surface. Multiplying $g$ by a further nonzero element
of $C$, we may assume that $U=S_g$ is smooth. The identities
\eqref{product} still hold, so $f^{-1}U\simeq U\times\A^2$ over $U$.

\subsection{Fibres over points and curves}

\begin{prop}\label{fibres}
For a closed point $p$ in the image of $f$, every irreducible component of
$X_p=f^{-1}(p)$ has dimension two and every irreducible component
of $Q_p=Q\times_S p$ has dimension one.

For each irreducible curve $L$ in $S\setminus U$, let
$\pi_L\in C$ be a prime equation of $L$. There
is a smooth dense open $L^\circ\subset L$ contained in $S_{\rm reg}$
and a connected finite \'etale cover $L'{}^\circ\to L^\circ$ of degree
$e_L\geq 1$ such that over $L^\circ$
\[
              f^{-1}(L^\circ)\simeq L'{}^\circ\times\A^2 .
\]
The opens $L^\circ$ may be chosen pairwise disjoint. The morphism
$f$ is smooth at all points above them.
\end{prop}

\begin{proof}
At $p$ the pullback of a system of parameters of $\OO_{S,p}$
cuts out the fibre set-theoretically. Thus every component has
codimension at most two in $X$. A component of codimension one
would have an irreducible equation in $A$ dividing every nonzero
element of $\mathfrak m_p\subset C$. By factorial closure both the
equation and the quotients belong to $C$. This would put the ideal
$\mathfrak m_p$ of height two inside a prime of height one. This proves the
dimension assertion for $X_p$, and that for $Q_p$ follows from
the torsor. 

For any prime divisor $L=V(\pi_L)$ of $S$, the scheme $X_L=X\times_S L$
is integral and dominates $L$, since $\pi_L$ is prime in $A$ and
$\pi_L A\cap C=\pi_L C$. Hence the constructible image of $f$ misses
at most finitely many points. Choose $u\in C$ nonconstant on $L$.
The element $p(u)$ supplied by Corollary~\ref{local} for this choice
of $u$ is a unit in $C'=C_{(\pi_L)}$. Writing $A'=A\otimes_C C'$ and
$R'=R\otimes_C C'$, we obtain
\[
                 A'=R'[s_D],\qquad Ds_D=1 .
\]
In particular $R'$ is of finite type over $C'$. The ring
$A'/\pi_L A'$ is a domain of transcendence degree two over
$\C(L)$, since its fraction field is $\Frac(A/\pi_L A)$.
It follows that $B=R'/\pi_L R'$ is a one-dimensional domain
of finite type over $\C(L)$.

Let $m$ be the largest nonnegative integer such that
$E(R')\subset\pi_L^m R'$. It is bounded by the $\pi_L$-adic
order in $A_{(\pi_L)}$ of any nonzero value of $E$ on $R'$.
As $E\pi_L=0$, the derivation $\pi_L^{-m}E$ is locally nilpotent
on $R'$ and induces a nonzero locally nilpotent $\C(L)$-derivation
on $B$. Indeed, a zero derivation on $B$ would give
$E(R')\subset\pi_L^{m+1} R'$, contrary to maximality.
Its kernel $K_L$ is algebraic over $\C(L)$ by the local
slice formula and hence is a field. A local slice therefore has
invertible derivative, giving $B=K_L[z]$. Setting $z=0$ shows
that $K_L$ is of finite type over $\C(L)$, so
$e_L=[K_L:\C(L)]$ is finite. Over the generic point of $L$ we
have obtained the affine plane over $K_L$.

Normalize $L$ in $K_L$. After deleting finitely many points of
$L$ the resulting finite map is a connected \'etale cover, since
the extension is separable. The generic isomorphism with the product
of this cover and $\A^2$ extends over a smaller dense open of $L$.
Indeed, on an affine open both $X_L$ and the product are finitely
presented over the curve. One can clear denominators for the images
of the generators in both directions, the defining relations and
the two composite identities. For the components of $S\setminus U$
we also remove singular points of the curves and of $S$, and all
pairwise intersections, to obtain the stated $L^\circ$.

Over a closed point of $L^\circ$ the scheme fibre is a disjoint
union of $e_L$ affine planes. At every closed point of that fibre
the kernel of $df$ is therefore two-dimensional. Since $X$ and
$S$ are smooth there of dimensions four and two, respectively,
the differential is surjective. The smoothness criterion and
openness of the smooth locus give the last assertion, since a
nonempty closed subset of $f^{-1}(L^\circ)$ contains a closed point.
\end{proof}

\section{The trace on the surface}\label{sec:trace}

We retain the notation of Section~\ref{sec:base}. In this section all
sheaves are taken in the classical topology. We use rational coefficients.
For the morphism $f:X\to S$ consider the complex
\[
                    \mathcal K=Rf_!\Q_X[4].
\]
The functor $f_!$ takes sections with support proper over the base.
Base change for this functor \cite[Proposition~3.2]{Nic} and the
composition law for direct images with proper supports give
\begin{align}
 (\mathcal H^i\mathcal K)_p&=H_c^{i+4}(X_p,\Q),\label{stalk}\\
 H_c^i(S,\mathcal K)&=H_c^{i+4}(\C^4,\Q)
 =\begin{cases}\Q&i=4,\\0&i\ne4.\end{cases}\label{total}
\end{align}
The second equality uses the real dimension eight of $X$.

\begin{lemma}\label{sheaf}
The complex $\mathcal K$ is concentrated in degree zero. The stalk
of $R^4 f_!\Q_X$ at $p$ has a basis indexed by the irreducible
components of $(X_p)_{\red}$.
\end{lemma}

\begin{proof}
For a nonempty fibre the map $X_p\to Q_p$ is a topologically trivial
bundle with fibre $\C$, by restriction of the continuous trivialization
of $\pi$. Hence $H_c^i(X_p,\Q)=H_c^{i-2}(Q_p,\Q)$ by the compactly
supported K\"unneth formula. The reduced space underlying $Q_p$ is a
separated curve, pure of dimension one. Each component is noncompact
by Lemma~\ref{nocomplete}. It follows that its compactly supported
cohomology is concentrated in degrees one and two. Indeed there is
no compact connected component, and a complex curve has real dimension
two. Thus only degrees three and four occur for $X_p$. The same
vanishing holds for the empty fibre.

For each component of $(X_p)_{\red}$ remove its singular locus and
its intersections with the other components. The discarded set has
complex dimension at most one, so its third and fourth compactly
supported cohomology groups vanish. Extension by zero therefore
identifies $H_c^4(X_p,\Q)$ with the direct sum of the top groups of
the remaining connected smooth surfaces. An oriented open ball
in each of them supplies the corresponding generator.

By \eqref{stalk}, $\mathcal K$ has cohomology sheaves only in
degrees $-1$ and $0$. On $U$ and on every $L^\circ$ the fibres
are disjoint unions of affine planes. Hence $\mathcal H^{-1}\mathcal K$
is supported on a finite set. Truncation in the lowest degree gives
\[
  H_c^0(S,\mathcal H^{-1}\mathcal K)=H_c^{-1}(S,\mathcal K)=0
\]
by \eqref{total}. A sheaf with finite support is the direct sum
of its skyscraper sheaves. Thus $\mathcal H^{-1}\mathcal K=0$.
\end{proof}

We now write $\mathcal K=R^4 f_!\Q_X$. For the inclusion
$j:U\hookrightarrow S$, the orientation of the planes in
\eqref{product} gives a restriction map
\[
                 \tau:\mathcal K\longrightarrow j_*\Q_U=\Q_S .
\]
Indeed the analytification of a normal complex variety is normal.
At any point, sufficiently small connected normal neighbourhoods are
irreducible, and deleting a proper analytic subset leaves them
connected. This gives the equality on stalks.

On $L^\circ$ the sheaf $\mathcal K$ is the permutation local system
of the $e_L$ planes. Its map to $\Q$ is summation. To see this, choose
a point in one of the planes. Since $f$ is smooth there, choose a
product chart $W=B\times V\subset f^{-1}V$ in which $f$ is projection,
where $B$ is an open ball in $\C^2$ and $V$ is a neighbourhood in $S$.
The positive orientation class of $B$ gives a section of
$R^4(f|_W)_!\Q_W$ over $V$. For $v:W\hookrightarrow f^{-1}V$ the
map $v_!\Q_W\to\Q_{f^{-1}V}$ induces a map from this sheaf to
$\mathcal K|_V$. On each fibre it is extension by zero, giving the
chosen basis vector on the special fibre and the generator on a
nearby fibre over $U$.
Complex orientations fix the sign in both cases.

Put $\mathcal F=\ker\tau$. Write $j_L:L^\circ\hookrightarrow S$ for
the locally closed inclusion and $W_L$ for the kernel of summation on
the permutation local system.

\begin{prop}\label{tracesurj}
The map $\tau$ is surjective. In particular $f$ is surjective.
Restriction induces an isomorphism of sheaves
\begin{equation}\label{extension}
         \mathcal F\xrightarrow{\ \sim\ }\bigoplus_L(j_L)_*W_L .
\end{equation}
\end{prop}

\begin{proof}
Let $\mathcal I$ and $\mathcal P$ be the image and cokernel of $\tau$,
respectively. The calculation on $L^\circ$ shows that $\mathcal P$
is supported on a finite set. Deleting finitely many points leaves
$H_c^2(S,\mathcal F)$ unchanged by the localization sequence. After
deleting the points outside $U\cup\bigcup_L L^\circ$, the curves
$L^\circ$ are disjoint and closed in the remaining space. Thus
\[
 H_c^2(S,\mathcal F)=\bigoplus_L H_c^2(L^\circ,W_L)=0.
\]
For the last equality, the finite covering $L'^\circ\to L^\circ$
is connected. Its monodromy is transitive, so a fixed vector in
the permutation representation is constant on all sheets.
Over $\Q$ the constant line and the zero-sum subspace are
orthogonal complements for the usual nondegenerate pairing. Hence
$H^0(L^\circ,W_L^\vee)=0$ and Poincar\'e duality gives the claim.

From $0\to\mathcal F\to\mathcal K\to\mathcal I\to0$ and
\eqref{total} we obtain $H_c^1(S,\mathcal I)=0$.
The connected affine surface $S$ is noncompact, so $H_c^0(S,\Q)=0$.
The sequence $0\to\mathcal I\to\Q_S\to\mathcal P\to0$ now gives
$H_c^0(S,\mathcal P)=0$. Thus $\mathcal P=0$. Every stalk of
$\mathcal K$ is nonzero, and \eqref{stalk} gives the asserted
surjectivity on complex points. The image of $f$ is constructible,
so it contains every point of $S$.

Using $\mathcal I=\Q_S$ in the first sequence gives
$H_c^0(S,\mathcal F)=H_c^1(S,\mathcal F)=0$. The kernel and the
cokernel of the map in \eqref{extension} are supported on a finite
set. The first vanishing gives injectivity. By transitivity,
$\Gamma(S,(j_L)_*W_L)=\Gamma(L^\circ,W_L)=0$.
Thus compactly supported sections of the cokernel inject into
$H_c^1(S,\mathcal F)=0$, proving surjectivity.
\end{proof}

Fix $p\in S(\C)$. For each analytic branch $\gamma$ at $p$ of each
$L$ through $p$, take a base point in the punctured branch.
Let $E_\gamma$ be the set of planes over it and $I_\gamma$ the
permutation group given by the monodromy around the puncture.
Ordinary direct image in \eqref{extension} takes sections on each
punctured branch, hence takes invariants under $I_\gamma$.
If $p\in L^\circ$, the local system extends across the centre,
so the sections on a small disc and on its punctured disc agree.
We obtain an isomorphism
\begin{equation}\label{branch}
 \mathcal K_p\ \simeq\
 \left\{\left(d,(v_\gamma)_\gamma\right)\ \middle|\
 \begin{aligned}
 &d\in\Q,\quad v_\gamma\in(\Q^{E_\gamma})^{I_\gamma},\\[-2pt]
 &\sum_{\ell\in E_\gamma}v_{\gamma,\ell}=d
                         \quad\text{for each }\gamma
 \end{aligned}\right\}.
\end{equation}
The map sends a germ to its trace and its restrictions. On the
kernel of the trace it is exactly \eqref{extension} on stalks.
Given data on the right, lift $d$ and then correct the difference
on all branches by this kernel isomorphism. In particular, the data
$d=1$ and $v_{\gamma,\ell}=1/e_L$ are realized by one germ, also
when the local monodromy has more than one orbit.

\section{Simultaneous intersection numbers}\label{sec:planes}

Continue to fix $p\in S(\C)$. Write
\[
 O=\OO^h_{S,p},\qquad K=\Frac O,\qquad
 A_O=A\otimes_C O,\qquad R_O=R\otimes_C O.
\]
Here $O$ is the henselization. It is a normal Noetherian local
domain of dimension two, faithfully flat over $\OO_{S,p}$.
We first identify the branches used in \eqref{branch} algebraically.

\subsection{Branches}
For $p\in L$, let $B=\OO_{L,p}$ and let $\widetilde B$ be its
normalization. This is a finite semilocal ring. Write $\widetilde L$
for the normalization of $L$. Henselization commutes with quotients,
and a finite algebra over a henselian local ring splits into its
local factors. Consequently
\[
 B^h=O/\pi_LO,\qquad
 \widetilde B\otimes_B B^h=
       \prod_{\substack{r\in\widetilde L\\r\mapsto p}}
                        \OO^h_{\widetilde L,r}
\]
by \cite[Tags \stacks{05WP}, \stacks{05WQ}]{SP}. Choose a nonzero
$b\in\mathfrak m_B$ with $b\widetilde B\subset B$ by clearing
denominators of generators. After inverting $b$ the product equals
$B^h[1/b]$, and each factor becomes a field. Since $b$ remains a
nonzerodivisor by flatness, all minimal primes survive. Thus the
height-one primes of $O$ over $\pi_L$ correspond to the points $r$.
The normalization of the analytic curve is an isomorphism away from
its isolated singularities. Small punctured discs about the same
points $r$ therefore index its analytic branches at $p$.

\subsection{Transverse planes}
For a finite $O$-algebra $T$ supplied with an $O$-map $A_O\to T$,
write $d(T)=\dim_K(T\otimes_O K)$. For a branch $\gamma$ belonging
to $L$, base change to an algebraic closure of the residue field
of the corresponding height-one prime. The fibre of $X$ is the disjoint
union of $e_L$ planes. Let $m_{\gamma\ell}(T)$ be the dimension over
that field of the factor of the finite algebra on plane $\ell$.
Equivalently this is the sum of its local lengths on that plane.
We specify below a common labelling by $E_\gamma$.

\begin{prop}\label{transverse}
There are finite $O$-algebras $T_j$ with $O$-maps $A_O\to T_j$,
torsion free as $O$-modules, and integers $b_j$ such that, writing
$d_j=d(T_j)$ and $m_{\gamma\ell j}=m_{\gamma\ell}(T_j)$, we have
\begin{equation}\label{count}
 N=\sum_j b_jd_j>0,\qquad
 \sum_j b_jm_{\gamma\ell j}=\frac{N}{e_L}
 \quad(\gamma\text{ a branch of } L,\ \ell\in E_\gamma).
\end{equation}
\end{prop}

\begin{proof}
For each irreducible component of $(X_p)_{\red}$ choose a smooth
point $x_j$ off the other components. Take an affine plane $P_j$
through $x_j$ complementary to the tangent space of that component.
Its two defining affine linear forms restrict to local coordinates
on the reduced component. Thus $P_j\to S$ is quasi-finite at $x_j$.
Let $T_j$ be the local ring there after base change to $O$. By
\cite[Tags \stacks{04GH}, \stacks{05WP}]{SP} it is finite over
$O$ and is the henselization of $\OO_{P_j,x_j}$. In particular its
completion is a power series ring in two variables over $\C$.
The ring $T_j$ is a two-dimensional regular local domain. Its kernel
over $O$ is prime and the quotient by the kernel has dimension two
by finiteness. Thus $O\to T_j$ is injective. This proves torsion
freeness and consequently freeness after localization at any height-one
prime of $O$, since that localization is a discrete valuation ring.

\smallskip
\noindent\emph{The class of the transverse plane.}
Take a small closed ball in $P_j$ about $x_j$ meeting the central
fibre only at $x_j$. Its boundary is compact and maps away from $p$.
After shrinking an analytic neighbourhood $V$ of $p$ we obtain a
closed submanifold $i:P\hookrightarrow Y=f^{-1}(V)$ by intersecting
the interior of the ball with $Y$. The restriction $a_P:P\to V$
is proper, since inverse images of compact subsets are closed in
the closed ball. Its fibres are compact analytic subspaces of a
domain in $\C^2$, hence finite by the maximum principle. Thus $a_P$
is finite.

Choose a closed ball in $X$ about $x_j$ whose intersection
with $P_j$ is the chosen ball. Let $W$ be the intersection of
its interior with $Y$.
On $W$ the two defining forms $\lambda_1,\lambda_2$ of $P_j$
have common zero set exactly $P$. They pull the positive local
orientation class at $0\in\C^2$ back to
$H^4(W,W\setminus P;\Q)$. Excision identifies this group with
$H^4(Y,Y\setminus P;\Q)$, also after restriction of the two pairs
to any fibre.
Under the identification
\[
 H^4(Y,Y\setminus P;\Q)=
       \operatorname{Hom}_{D(Y)}(i_*\Q_P,\Q_Y[4])
\]
this is the Thom morphism. Here $D(Y)$ denotes the derived category
of sheaves of rational vector spaces. Indeed, for the complementary
open immersion $u$ the triangle
$u_!\Q_{Y\setminus P}\to\Q_Y\to i_*\Q_P\to u_!\Q_{Y\setminus P}[1]$
gives the asserted identification by applying
$R\operatorname{Hom}(-,\Q_Y)$. By adjunction the map from the
middle term to the first becomes restriction of cochains from $Y$
to $Y\setminus P$, whose shifted cone computes the relative group. Pulling the triangle back to
a fibre gives the same description for the closed intersection
in that fibre. Applying $R(f|_Y)_!$ to the Thom morphism gives
\[
                (a_P)_*\Q_P\longrightarrow \mathcal K|_V.
\]
Indeed $a_P$ is proper with finite fibres, so its higher direct
images vanish. By naturality of proper-support base change, the
value of the image of $1$ at $y\in V$ is the pulled-back relative
class on $X_y$, mapped to $H_c^4(X_y,\Q)$ using the finite support
$P\cap X_y$. Indeed, put $Z=P\cap X_y$ and let $i_y:Z\hookrightarrow X_y$.
For an injective resolution $\mathcal J^\bullet$ of $\Q_{X_y}$,
evaluation on $1_Z$ identifies
$\operatorname{Hom}((i_y)_*\Q_Z,\mathcal J^\bullet)$ with
$\Gamma_Z(X_y,\mathcal J^\bullet)$ by the same open--closed sequence.
Since $Z$ is finite, these sections have compact support, and inclusion
in $\Gamma_c(X_y,\mathcal J^\bullet)$ gives the stated map.

In local terms each point of the intersection contributes
the degree of the two defining forms restricted to the fibre wherever
the reduced fibre is smooth.

At $x_j$ these forms are coordinates on the smooth reduced component,
so the germ gives its basis vector in Lemma~\ref{sheaf}, with
coefficient $+1$. At a point $x$ over $U$ or $L^\circ$, the fibre
is smooth and the local degree is
\begin{equation}\label{length}
 \dim_{\C}\OO^{\rm an}_{X_y,x}/(\lambda_1,\lambda_2)
 =\dim_{\C}\OO^{\rm an}_{P,x}/\mathfrak m_y\OO^{\rm an}_{P,x},
\end{equation}
where $\mathfrak m_y$ is the maximal ideal at $y$. To verify the
degree formula, the isolated zero gives a finite map germ from a smooth
surface to $\C^2$ \cite[Theorems 1.66 and 1.67]{GLS}. Its local
algebra before taking the fibre is free over the target local ring.
In fact the two parameters form a regular sequence on the source
by the Cohen--Macaulay property, so the Auslander--Buchsbaum formula
gives projective dimension zero. Its rank is the length of the
fibre algebra. On a sufficiently small finite representative this
module stays free, and a nearby regular value has that many preimages,
each of local degree $+1$ by complex orientation. Invariance of
degree under a small perturbation proves the formula. The equality
in \eqref{length} follows by imposing both sets of equations in the
ambient space.

\smallskip
\noindent\emph{Comparison of lengths.}
Set $B_{\rm an}=\OO^{\rm an}_{S,p}$. Since analytic local rings
are henselian there is a natural homomorphism
\[
            T_j\otimes_O B_{\rm an}
                    \longrightarrow \OO^{\rm an}_{P,x_j}.
\]
Both sides are finite $B_{\rm an}$-modules. The $\mathfrak m_p$-adic
and maximal ideal topologies agree on each finite local algebra since
the closed fibre is Artinian local. Completion commutes with finite
base change, and the completions of the algebraic, henselian and
analytic local rings of $S$ at $p$ agree. The completed map identifies
two copies of the formal power series ring of the plane at $x_j$,
fixing its two coordinates. Thus the map is an isomorphism by faithful
flatness of completion, compatible with the maps from $A_O$.
Put $\mathcal M=(a_P)_*\OO_P$. Finiteness gives
$\mathcal M_y=\prod_{x\in a_P^{-1}(y)}\OO^{\rm an}_{P,x}$,
and $\mathcal M$ is coherent \cite[Theorem~1.67]{GLS}.
At $p$ there is only the one factor at $x_j$.
Choose $0\ne b\in O$ such that $(T_j)_b$ is free of rank $d_j$
by clearing the denominators of a generic basis and its inverse.
The image of $b$ in $B_{\rm an}$ is nonzero by comparison of
completions. The basis and its inverse over $(B_{\rm an})_b$ extend
off the zero set of a representative of $b$ after shrinking $V$.
Indeed one clears powers of $b$ in the two maps and their composite
identities, using coherence. Thus at a general $y\in V\cap U$ the
fibre dimension of $\mathcal M$ equals $d_j$, and is the sum of the
lengths in \eqref{length}. This computes the trace in \eqref{branch}.

Fix a branch corresponding to $r\in\widetilde L$. Normalize
$\widetilde L$ in a Galois closure of $K_L/\C(L)$ and choose one
point $r'$ above $r$ for all $j$. Lift the chosen base point of
the punctured branch to the punctured disc at $r'$ and label the
split planes by their values there, using this lift for all $j$.
One may shrink all the discs simultaneously and transport the labels
along paths in the punctured branches.
Put $F'$ equal to the fraction
field of the henselian local ring at $r'$ of this new curve.
It contains the residue field of the height-one prime belonging
to the branch, by the normalization calculation above. The planes
split over $F'$, so the idempotents selecting them act on
$T_j\otimes_O F'$. The dimensions of their images are unchanged
upon extending to either an algebraic closure or the field of
meromorphic germs at $r'$. Both maps from $O$ to the analytic
local ring at $r'$ agree by the universal property of henselization,
since they extend the same local map from $\OO_{S,p}$.
In fact let $\eta$ be the map from a small disc at $r'$ to $V$
and let $M'$ be the field of meromorphic germs there. The comparison
at $p$ gives an isomorphism compatible with the $A_O$-actions
\[
 (\eta^*\mathcal M)_{r'}\otimes_{\OO^{\rm an}_{r'}} M'
       \simeq (T_j\otimes_O F')\otimes_{F'} M'.
\]

On a small punctured disc about $r'$ these idempotents are regular
and give the separate planes of the covering. The pullback of the
coherent module $\mathcal M$ to the disc is locally free
away from its centre after shrinking, since its torsion is supported
on a discrete set. The direct summands cut out by the idempotents
are locally free there as well. By the product description over
$L^\circ$ the projectors come from the algebra of the split cover
over the function field of the Galois closure. Thus they act
meromorphically at $r'$. After we divide out the torsion and
choose a local frame, the trace of each projector is meromorphic
and equals the constant rank on the punctured disc. Hence it also
equals the rank over the field of meromorphic germs. The fibre
dimensions of the summands are the sums of the lengths in
\eqref{length} on the individual planes. This proves that the
coordinates of the $j$-th basis vector in \eqref{branch} are
$d_j$ and the $m_{\gamma\ell j}$. Changing the choice over the
branch only permutes the labels simultaneously for all $j$.

Finally, express the vector with trace one and entries $1/e_L$
on each branch in this rational basis. Multiplying its coefficients by
a common positive denominator $N$ gives the integers $b_j$ of
\eqref{count}.
\end{proof}

\begin{example}
On $\C[x,y,z,w]$ take $D=\partial_w$. Put $P(z)=z^2(z-1)$,
$v=xy+P(z)$ and $E=x\partial_z-P'(z)\partial_y$ on $\ker D$.
The derivation $E$ is triangular and $Ev=0$. Inverting $x$ gives
$\C[x,x^{-1},v,z]$ with $E=x\partial_z$. Its kernel intersects
$\C[x,y,z]$ in $\C[x,v]$. Indeed, for $F\in\C[X,T]$, the condition
$F(x,v)\in x\C[x,y,z]$ implies $F(0,P(z))=0$, hence $F(0,T)=0$.
Cancelling powers of $x$ proves the assertion. Thus $S=\A^2_{x,v}$
and $f=(x,v)$. Extend $E$ by $Ew=0$. In \eqref{product} take
$s=z$, $t_1=w$ and $g=x$.

Over $x=0$ the planes are indexed by the roots of $P(z)=v$.
Since $P'(z)=z(3z-2)$, there are three distinct roots away from
$v=0,-4/27$. At $p=(0,0)$ there are two reduced components, given
by $x=z=0$ and by $x=z-1=0$, with multiplicities two and one.
On the plane $y=w=0$ the map is $(x,z)\mapsto(x,P(z))$.
Take separate balls at the two points of intersection with $X_p$.
Near $z=0$ the factor $z-1$ has a holomorphic square root, so in a
local coordinate the second entry is a square. Near $z=1$ it is
a local coordinate. Thus local monodromy exchanges two sheets and
fixes the third. In the order consisting of the trace followed by
the three sheet counts, the two columns of \eqref{branch} are
\[
                    (2,1,1,0),\qquad (1,0,0,1).
\]
On the central reduced components the two classes are the separate
basis vectors, since $y,w$ are coordinates on each component.
The two weights $1,1$ give $N=3$ in \eqref{count}.
\end{example}

\section{Discs over the boundary curves}\label{sec:discs}

Fix a closed point $p\in S$ and retain the notation of
Proposition~\ref{transverse}. We shall construct a monic polynomial
$P(T)\in O[T]$ of degree $N$ from the integers $b_j$ in \eqref{count}.
The values of $s$ on the transverse planes determine the factors of a
rational function. We compute its polynomial part simultaneously on all branches
through $p$.

By flatness of $C\to O$, taking the kernel of $D$ commutes with this
base change. Thus
\[
 R_O=\ker(D\colon A_O\to A_O),\qquad
 (R_O)_g=O_g[s],\qquad (A_O)_g=O_g[s,t_1]
\]
by \eqref{product}. Also $g$ is a nonzerodivisor on $A_O$, by the same
flatness, so $A_O$ is a domain. It is Noetherian since it is of finite
type over $O$. The map $A\to A_O$ is ind-\'etale. At any prime of $A_O$
the induced local homomorphism is flat with closed fibre a field
\cite[Tag~\stacks{0AH1}]{SP}. A regular system of parameters downstairs
therefore generates the maximal ideal upstairs, and going down gives
the reverse bound on dimension. Hence $A_O$ is regular. Moreover, no
height-one prime of $A_O$ lies over the closed point of $\Spec O$.
Its contraction to $A$ would have height at most one by flatness and
would contain $\mathfrak m_p A$, contrary to the pure dimension two of $X_p$.

\subsection{Comparison of the branches}
If $g$ is a unit in $O$, there are no branches to compare.
Let $\mathfrak q$ be a height-one prime of $O$ containing $g$.
By going down for flat maps and $g\ne0$, it contracts to $(\pi_L)$ for one boundary curve $L$ through $p$.
Write $\varpi=\pi_L$.
In the discrete valuation ring $O_{\mathfrak q}$
the element $\varpi$ is a uniformizer and the residue extension of
$\C(L)$ is separable algebraic \cite[Tag~\stacks{07QQ}]{SP}.
Choose a common algebraic closure $\Omega$ of these residue fields.
Consider the complete discrete valuation rings
\[
 V_0=\widehat{(C_{(\varpi)})^{\mathrm{sh}}},\qquad
 V=\widehat{(O_{\mathfrak q})^{\mathrm{sh}}},
\]
where the strict henselizations are taken with respect to $\Omega$
\cite[Tag~\stacks{0AP3}]{SP}. Functoriality gives a homomorphism
$V_0\to V$ inducing the identity of $\Omega$
\cite[Tag~\stacks{04GU}]{SP}. It preserves the uniformizer $\varpi$,
so it is an isomorphism on each successive quotient of the
$\varpi$-adic filtration. It is therefore an isomorphism modulo
$\varpi^m$ for every $m\ge 1$ and hence an isomorphism.

Put $F=\Frac V$ and let $v$ denote its valuation with $v(\varpi)=1$.
Under the preceding identification we have
\[
 B_V=A_O\otimes_O V=A\otimes_C V_0.
\]
The algebra $A_O\otimes_O O_{\mathfrak q}$ is torsion free over the
discrete valuation ring $O_{\mathfrak q}$, hence flat. Consequently
$B_V$ is flat over $V$ and embeds in its generic fibre $F[s,t_1]$.
Its special fibre is the disjoint union of $e_L$ reduced affine planes
over $\Omega$, indexed by the $\C(L)$-embeddings of $K_L$ in $\Omega$.
At the generic point of each plane the local ring of $\Spec B_V$ is
a discrete valuation ring, since its maximal ideal is generated by
the nonzero element $\varpi$.

\subsection{The discs determined by \texorpdfstring{$s$}{s}}
For a plane $\Lambda$ write $v_\Lambda$ for the resulting valuation, normalized
to extend $v$. Set
\[
 n_\Lambda=\max\{m\in\Z_{\ge 0}\mid v_\Lambda(s-c)\ge m\text{ for some }c\in V\}.
\]
The set contains zero. If it were unbounded, we could choose $c_m$
with $v_\Lambda(s-c_m)\ge m$ for all $m$. Then
$v(c_m-c_{m'})\ge\min(m,m')$, so the $c_m$ would converge in $V$
to some $c$. This gives $v_\Lambda(s-c)\ge m$ for every $m$, contradicting
the transcendence of $s$ over $F$. A centre $c$ attaining $n_\Lambda$
is unique modulo $\varpi^{n_\Lambda}$. The residue of
$(s-c)/\varpi^{n_\Lambda}$ at $\Lambda$ is transcendental over $\Omega$.
Indeed, an algebraic residue would belong to $\Omega$, and adding
$\varpi^{n_\Lambda}$ times a lift of the residue to $c$ would improve the
approximation.

By uniqueness in the functoriality of strict henselization, each
element of $\operatorname{Gal}(\Omega/\C(L))$ lifts to an automorphism
of $(C_{(\varpi)})^{\mathrm{sh}}$ over $C_{(\varpi)}$. These lifts
act on $V_0$ by continuity and hence on $A\otimes_C V_0$, fixing
$\varpi$ and $s$. Since $K_L$ is a field, the group permutes the
planes transitively. Thus all $n_\Lambda$ have a common value $n$, and
the classes of the centres modulo $\varpi^n$ are equivariant.
Only the data on $A\otimes_C V_0$ enter this use of the Galois action.
This argument works even when the planes split into several orbits
over the residue field of $\mathfrak q$.

In a valued extension of $F$ associate to $\Lambda$ the disc
$v(T-c)\ge n$. Two such discs are either equal or disjoint. Write
$c_1,\ldots,c_d\in V$ for centres of the distinct discs. The group
is transitive on these discs, each of which corresponds to $e_L/d$
planes. For $i\ne k$ the integers
\[
                   a_{ik}=v(c_i-c_k)<n
\]
are independent of the lifts of the centres. The data $n,d,(a_{ik})$
come from $V_0$, so they are the same up to relabelling for all
branches of $L$ at $p$. If $n=0$, there is just one disc.

For every plane $\Lambda$ corresponding to disc $i$ we have
\begin{equation}\label{disc-expansion}
 s=c_i+\varpi^n z_i,\qquad
 \overline z_i\in\Omega(\Lambda)\ \text{transcendental over }\Omega .
\end{equation}
In fact $z_i$ is regular on the open set obtained by deleting all
other planes of the special fibre. To see this, whenever a regular
function on that open set has positive $v_\Lambda$, it vanishes on the
whole reduced special fibre there. It is locally divisible by $\varpi$,
and the quotients glue since $\varpi$ is a nonzerodivisor. Apply this
successively $n$ times to $s-c_i$.

\subsection{Counting roots}
Let $\Phi_j(T)$ be the characteristic polynomial of multiplication by
the image of $s$ on $T_j\otimes_O K$. At every height-one prime
of $O$, the localization of $T_j$ is free of rank $d_j$. Thus
$\Phi_j$ has coefficients in each such localization of $O$ and hence
in $O$ by normality \cite[Tag~\stacks{031T}]{SP}.

Over $V$ the finite free algebra $T_j\otimes_O V$ is a product of
finite local algebras \cite[Tag~\stacks{04GH}]{SP}. Each factor is
free over $V$, of rank equal to its special fibre length since
$\Omega$ is algebraically closed. If its closed point maps to $\Lambda$,
its whole spectrum maps into the open set used in
\eqref{disc-expansion}, because an open set containing the closed
point of a local scheme is the whole scheme. On this factor the
eigenvalues of multiplication by $z_i$ are integral over $V$.
Consequently all roots $\beta$ contributed by this factor to $\Phi_j$
satisfy $v(\beta-c_i)\ge n$, with $v$ extended to an algebraic
closure of $F$. Counting with multiplicity, their number is the rank
of the factor. Summing these ranks over the points on a given plane
gives precisely $m_{\gamma\ell j}$ of Proposition~\ref{transverse},
where $\gamma$ corresponds to $\mathfrak q$ and $\ell$ to the plane.

It follows from \eqref{count} that in each distinct disc the total
number of roots of the $\Phi_j$, counted with their multiplicities and
weights $b_j$, is the positive integer
\begin{equation}\label{disc-count}
                 h=\frac{e_L}{d}\frac{N}{e_L}=\frac{N}{d}.
\end{equation}
Define
\[
 M(T)=\prod_j \Phi_j(T)^{b_j},\qquad
 P(T)=[M(T)]_{\ge 0,\infty},
\]
where the brackets retain the nonnegative powers of $T$ in the
Laurent expansion at infinity. Dividing the monic numerator of $M$
by its monic denominator over $O$ shows that $P$ is monic in $O[T]$
of degree $\sum_j b_jd_j=N$. For each boundary curve $L$ through $p$ put
\begin{equation}\label{disc-weight}
             w_L=h\Bigl(n+\sum_{k\ne i}a_{ik}\Bigr).
\end{equation}
Transitivity on the discs and invariance of the contact orders
$a_{ik}$ under this action make the sum independent of $i$.
The comparison with $V_0$ makes $w_L$ independent of the branch.

\begin{lemma}\label{polynomial-part}
For every branch and every disc $i$ above it, the polynomial
\[
                  \varpi^{-w_L}P(c_i+\varpi^n Z)
\]
belongs to $V[Z]$ and its reduction modulo $\varpi$ has degree
exactly $h$.
\end{lemma}

\begin{proof}
Work in a finite extension of $F$ splitting all the $\Phi_j$ and write
$\mathcal V$ for its valuation ring. Keep $v(\varpi)=1$ and take
reductions over $\mathcal V$ modulo its maximal ideal. Write
$w=w_L$ and $Z_i=(T-c_i)/\varpi^n$. Let $\nu_i$ be the Gauss
valuation in the coordinate $Z_i$. On polynomials it takes the
minimum of the coefficient valuations, and on fractions it takes
the difference of the two values. Multiplicativity follows by
scaling each polynomial to have nonzero reduction and multiplying
the reductions.

For a root $\beta$ in disc $i$, the factor $(T-\beta)/\varpi^n$
is integral and monic linear in $Z_i$. For a root in disc $k\ne i$,
$v(c_i-\beta)=a_{ik}$, so $(T-\beta)/\varpi^{a_{ik}}$ reduces to a
nonzero constant in this coordinate. By \eqref{disc-count} and
\eqref{disc-weight} the powers extracted from the numerator and
denominator differ in exponent by $w$. Thus
\[
       \varpi^{-w}M(T)=
       \frac{A_i(Z_i)}{B_i(Z_i)U_i(Z_i)}
\]
with $A_i,B_i,U_i\in\mathcal V[Z]$. Here $B_i$ is the monic product
of the normalized denominator factors from disc $i$, and $U_i$
contains those from the other discs. In particular $\overline U_i$
is a nonzero constant. The fraction has $\nu_i$-value zero and its
reduction has a pole of order $h$ at infinity, by the count of the
linear factors in this disc.

Choose $J_i\in\mathcal V[Z]$ with
\[
       \deg J_i<\deg B_i,\qquad A_i-J_iU_i\equiv 0\pmod {B_i}.
\]
If $B_i=1$, take $J_i=0$. Otherwise multiplication by $U_i$ on the
free $\mathcal V$-module $\mathcal V[Z]/(B_i)$ reduces to an
invertible scalar matrix, so its determinant is a unit. Applying
its inverse to the class of $A_i$ and taking the remainder gives
$J_i$. It follows that
\[
                     M_i(T)=\varpi^w\frac{J_i(Z_i)}{B_i(Z_i)}
\]
vanishes at infinity, has poles only in disc $i$, and leaves
$M-M_i$ regular throughout that disc. Divisibility by the full
$B_i$ accounts also for multiple roots. Removing these fractions
from $M$ leaves no finite poles, whence
\[
                         P=M-\sum_i M_i .
\]

For $k\ne i$ we have $\nu_k(Z_i)=a_{ik}-n<0$. As $B_i$ is monic,
its leading term has strictly smallest value at $Z_i$ for $\nu_k$.
If $J_i\ne0$, then
\[
 \nu_k(\varpi^{-w}M_i)
       \ge (\deg J_i-\deg B_i)(a_{ik}-n)>0.
\]
In its own disc $\varpi^{-w}M_i$ has nonnegative value and reduces
to a fraction vanishing at infinity, since $B_i$ stays monic.
Thus in the coordinate $Z_i$ the polynomial $\varpi^{-w}P$ has
integral coefficients. Its reduction has the same pole order $h$
at infinity as the reduction of $\varpi^{-w}M$, since only the
fraction from disc $i$ can contribute to the subtraction there.
Finally the coefficients lie in $F$, and $\mathcal V\cap F=V$.
The reduction over $V$ therefore has degree $h$ as well.
\end{proof}

\begin{example}
To see the effect of negative exponents in Lemma~\ref{polynomial-part},
let $u$ be an indeterminate, $\Omega$ an algebraic closure of
$\C(u)$, and $V=\Omega[[\varpi]]$. Choose $a\in\Omega$ with $a^2=u$.
Put
\[
          \Psi(T)=T^2-u\varpi^2,\qquad
          M(T)=\frac{(\Psi(T)-\varpi^3)^4}{\Psi(T)^2}.
\]
The two discs with centres $\pm a\varpi$ and $n=2$ are exchanged
by a Galois automorphism over $\C(u)$ fixing $\varpi$, since $u$ has
odd order at zero. Their contact order is one. Substitution gives
\[
      \varpi^{-3} \Psi(\pm a\varpi+\varpi^2 Z)=\pm 2aZ+\varpi Z^2 .
\]
The reduced equations $\pm 2aZ=1$ have simple roots. Hensel's
lemma therefore gives a root of $\Psi(T)-\varpi^3$ in each disc,
accounting for both roots. Each disc also contains a double pole of $M$.
Hence $h=4-2=2$ and $w=2(2+1)=6$. Expanding gives
\[
 M=\Psi^2-4\varpi^3 \Psi+6\varpi^6-\frac{4\varpi^9}{\Psi}
                             +\frac{\varpi^{12}}{\Psi^2}.
\]
The first three terms give $P$. In the two coordinates the reductions
of $\varpi^{-6}P$ are $4uZ^2\mp 8aZ+6$, both of degree two.
\end{example}

\section{Integrality and finite generation}\label{sec:integrality}

With $P$ as in Section~\ref{sec:discs}, put
\[
 \Delta=\prod_{\substack{L\subset S\setminus U\\ p\in L}}
                  \pi_L^{w_L},\qquad H=\frac{P(s)}{\Delta}\in K[s],
\]
where the product runs over the boundary curves through $p$ and is
one if there are none.

\begin{prop}\label{finite-local}
We have $H\in R_O$, and $R_O$ is a finite module over the polynomial
ring $O[H]$. In fact it is the integral closure of $O[H]$ in $K(s)$.
\end{prop}

\begin{proof}
For a height-one prime $\mathfrak q$ of $O$ containing $g$, use the
notation of Section~\ref{sec:discs}. In $V$ the element $\Delta$ is
$\varpi^{w_L}$ times a unit. Substituting \eqref{disc-expansion}
into Lemma~\ref{polynomial-part} gives divisibility of $P(s)$ by
$\Delta$ on a neighbourhood of every plane of the special fibre of
$\Spec B_V$. Away from this fibre $\Delta$ is invertible. Hence
$P(s)$ vanishes in $B_V/\Delta B_V$. By faithful flatness of
$O_{\mathfrak q}\to V$, the same divisibility holds in
$A_O\otimes_O O_{\mathfrak q}$. Every height-one prime of $A_O$
containing $\Delta$ lies over such a $\mathfrak q$, since none lies
over the closed point of $\Spec O$. Normality of $A_O$ now gives
$H\in A_O$. The derivation $D$ annihilates $s$ and the coefficients
of $P$ as well as $\Delta$, so $H\in R_O$.

Take $r\in R_O$ and write $r=r_0(s)$ with $r_0(T)\in O_g[T]$.
For every $\mathfrak q$ as above and every disc $i$ we have
\begin{equation}\label{integral-values}
                     r_0(c_i+\varpi^n Z)\in V[Z].
\end{equation}
Indeed, choose a plane $\Lambda$ corresponding to $i$. For a nonzero
polynomial over $F$, substitution of $z_i$ for $Z$ gives $v_\Lambda$-value
equal to the minimum of the coefficient valuations. After dividing
by the corresponding power of $\varpi$, the reduction is a nonzero
polynomial evaluated at the transcendental $\overline z_i$. Now
\eqref{integral-values} follows since the substituted element $r$
is regular at the generic point of $\Lambda$.

For an indeterminate $Y$ consider the $O_g[Y]$-algebra
\[
              \mathcal B=O_g[Y][T]/(P(T)-\Delta Y).
\]
It is free as a module with basis $1,T,\ldots,T^{N-1}$. Let
$\chi_r(X)\in O_g[Y][X]$ be the characteristic polynomial of
multiplication by $r_0(T)$ on $\mathcal B$. We claim that
$\chi_r(X)\in O[Y][X]$.

Fix $\mathfrak q$ again and give $F(Y)$ the Gauss valuation in $Y$,
extended to a splitting field of $P(T)-\Delta Y$. In each disc the
polynomial
\[
           \varpi^{-w_L}\bigl(P(c_i+\varpi^n Z)-\Delta Y\bigr)
\]
has integral coefficients and reduction of degree $h$. Indeed,
Lemma~\ref{polynomial-part} gives this degree for the first term,
and the second term is integral and constant in $Z$, whereas $h>0$.
It follows that exactly $h$ roots in the $Z$ coordinate are integral,
counted with multiplicity. To see this, factor the polynomial into
linear factors and a scalar. For each nonintegral root $\alpha$
write its factor as $-\alpha(1-Z/\alpha)$. The parenthesis reduces
to one, while the factors of integral roots remain monic linear.
The scalar after extracting all the $-\alpha$ is a unit, since the
polynomial has Gauss value zero. The degree of the reduction is
therefore the required count.

Thus $P(T)-\Delta Y$ has $h$ roots in each disc, and these exhaust
its roots since the discs are disjoint and $dh=N$. By
\eqref{integral-values} every such root $\beta$ has $r_0(\beta)$
integral for the extended valuation. Over the splitting field
\[
                     \chi_r(X)=\prod_\beta (X-r_0(\beta)),
\]
since multiplication by $T$ has companion matrix with characteristic
polynomial $P(T)-\Delta Y$ and can be triangularized over this field.
Consequently every coefficient of $\chi_r$ has
nonnegative Gauss valuation in $Y$. Each of its coefficients in
$Y$ thus belongs to $K\cap V=O_{\mathfrak q}$. For height-one
primes avoiding $g$ this membership already follows from the
construction over $O_g$. Intersecting all the height-one
localizations of $O$ proves the claim. Applying Cayley--Hamilton
in $\mathcal B$ and then mapping to $K[s]$ by setting $Y=H$ and $T=s$ gives a monic
equation for $r$ over $O[H]$.

Write $B=O[H]$. Since $H$ is a polynomial of degree $N>0$ in the
transcendental element $s$ over $K$, it is transcendental over $K$
and $B$ is Noetherian and normal. By \eqref{product}, $\Frac R_O=K(s)$. This field has
basis $1,s,\ldots,s^{N-1}$ over $K(H)$. Indeed, the monic equation
$P(s)-\Delta H=0$ gives spanning, and after clearing denominators
the nonzero terms $f_i(H)s^i$ with $f_i\in K[Y]$ and $0\le i<N$
have distinct degrees modulo $N$ in $s$. Denote the field trace by
$\Tr$ and form
\[
          G=(\Tr(s^{i+j}))_{0\le i,j<N},\qquad \delta=\det G .
\]
Separability gives $\delta\ne0$. For $r\in R_O$, all $\Tr(rs^i)$
belong to $B$, since they are sums of integral conjugates and lie
in $K(H)$. This also gives $G\in\operatorname{Mat}_N(B)$. Solving
for the coordinates of $r$ in the power basis by the trace pairing
yields
\[
                  R_O\subseteq\delta^{-1}\sum_{i=0}^{N-1}Bs^i .
\]
Hence $R_O$ is finite over $B$ by Noetherianity. Finally
$A_O\cap K(s)=R_O$ because $D$ kills $K(s)$. The normality of
$A_O$ therefore gives the asserted description as an integral closure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{slice} over $\C$]
By Noether normalization choose $u,v\in C$ such that the morphism
$S\to\A^2_{u,v}$ is finite. By Corollary~\ref{local} there are
nonzero one-variable polynomials $\alpha,\beta$ such that $D$ has a slice
after inverting $\alpha(u)$ and also after inverting $\beta(v)$. Thus both
$R_{\alpha(u)}$ and $R_{\beta(v)}$ are of finite type over the corresponding
localizations of $C$, by \eqref{sliceformula}. The complement of
these two principal opens in $S$ is the finite set
\[
                        \Sigma=V_S(\alpha(u),\beta(v)),
\]
since its image lies in a finite subset of the plane.

For $p\in\Sigma$ write $R_p=R\otimes_C C_p$. Choose finitely many
$O$-algebra generators of $R_O=R_p\otimes_{C_p}O$ by
Proposition~\ref{finite-local}. Express them as finite sums of
simple tensors and let $B_p'$ be the $C_p$-subalgebra of $R_p$
generated by all the first factors. Then
$(R_p/B_p')\otimes_{C_p}O=0$, so $R_p=B_p'$ by faithful flatness.
Take the numerators in $R$ of finite sets of algebra generators
on the two principal opens and at these finitely many localizations.
Let $B'\subseteq R$ be the $C$-subalgebra they generate. At every
maximal ideal of $C$ the localizations of $B'$ and $R$ coincide.
Hence $R/B'=0$, since the annihilator of any nonzero element of
this module would be contained in a maximal ideal at which the
element survives. Thus $R$ is finitely generated over $C$ and
therefore over $\C$.

Corollary~\ref{local} now gives a global slice for $D$. The remaining
assertions follow from \eqref{sliceformula} and the discussion
following it.
\end{proof}

\section{Change of field and a five-dimensional example}\label{sec:descent}

\begin{proof}[Completion of the proof of Theorem~\ref{slice}]
Let $k$ be any field of characteristic zero. Let $k_0$ be the subfield
generated over $\Q$ by the coefficients of the action on the four
coordinates. The group law is a polynomial identity, hence holds over
$k_0$. The argument at the beginning of Section~\ref{sec:quotient}
that \eqref{graph} is a closed immersion applies over $k$. Surjectivity
of the corresponding homomorphism of coordinate rings descends to
$k_0$, since its cokernel vanishes after the faithfully flat extension
to $k$. Thus the action over $k_0$ is proper.

Choose an embedding $k_0\hookrightarrow\C$, by first sending a finite
transcendence basis to algebraically independent numbers and then
extending over the finite algebraic extension. The complex action is
proper and has a slice of some total degree $m$. Write
$t=\sum_{|\alpha|\le m}c_\alpha x^\alpha$. Equating coefficients in
\[
                \sum_{|\alpha|\le m}c_\alpha D(x^\alpha)=1
\]
gives a finite linear system over $k_0$. Since its coefficient and
augmented matrices have equal rank over $\C$, they have equal rank
over $k_0$. A solution over $k_0$ gives a slice over $k$, as required.
\end{proof}

\begin{example}[Winkelmann {\cite{Wi}}]\label{five}
Let $a,b,x,y,z$ be coordinates on $\A^5_{\C}$. Put
$w=ay-bx$ and consider
\[
       D=a\partial_x+b\partial_y+(1+w)\partial_z.
\]
Since $Dw=ab-ba=0$, the exponential fixes $a,b$ and takes
$(x,y,z)$ to $(x+\lambda a,y+\lambda b,z+\lambda(1+w))$.
If $\Delta x,\Delta y,\Delta z$ denote the three coordinate
differences, then
\[
                  \Delta z-y\Delta x+x\Delta y=\lambda.
\]
Thus the comorphism of \eqref{graph} contains $\lambda$ and the
coordinates of the first point in its image. It is surjective,
so the action is proper.

The invariants $u=(1+w)x-az$ and $v=(1+w)y-bz$ satisfy
$a v-b u=w(1+w)$. They define, together with $a,b,w$, a map to
\[
   Y=\{(a,b,w,u,v)\mid a v-b u=w(1+w)\}.
\]
Its image avoids $F=V_Y(a,b,1+w)$ because $a=b=0$ forces $w=0$.
Over $a\ne0$ take $t=x/a$. Then $x=at$, $y=w/a+bt$ and
$z=(1+w)t-u/a$. Substituting gives $(1+w)y-bz=v$ by the
equation of $Y$. Over $b\ne0$ take $t=y/b$, so $x=at-w/b$,
$y=bt$ and $z=(1+w)t-v/b$, which gives $(1+w)x-az=u$.
Finally, over $1+w\ne0$ take $t=z/(1+w)$, so
\[
 x=u/(1+w)+at,\qquad y=v/(1+w)+bt,\qquad z=(1+w)t.
\]
Here $ay-bx=(av-bu)/(1+w)=w$. On all three opens $Dt=1$,
giving the geometric quotient $Y\setminus F$.

The equation of $Y$ is primitive and linear in $v$ over
$\C[a,b,w,u]$, hence irreducible. Vanishing of its partial derivatives
would require $a=b=u=v=0$ and $2w+1=0$, inconsistent with the
equation. Thus $Y$ is smooth, and $F\simeq\A^2$ has codimension two.
By normality, every regular function on $Y\setminus F$ extends to $Y$.
If $Y\setminus F$ were affine, the inclusion would therefore be an
isomorphism. This proves that the quotient is nonaffine. A global
slice would give an affine quotient by \eqref{sliceformula}.
\end{example}

\end{document}